\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,graphicx,fancyhdr}
\usepackage[a4paper,left=24mm,right=24mm,top=24mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage{tikz,xcolor}
\usepackage[hidelinks,pdfauthor={},pdftitle={Andante: Prime-window criteria for the Riemann hypothesis and its Dirichlet extensions}]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{}
\renewcommand{\headrulewidth}{.35pt}
\newcommand{\act}[2]{\clearpage\phantomsection\pdfbookmark[1]{#2}{pg#1}{\large\itshape #1}\par\vspace{2pt}{\LARGE #2}\par\medskip}
\newcommand{\subt}[1]{\par\smallskip{\large\bfseries #1}\par}
\newcommand{\fig}[2]{\begin{center}\includegraphics[width=.94\linewidth]{#1.pdf}\end{center}\vspace{-6pt}{\small #2\par}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf1}
\newcommand{\half}{\tfrac12}
\newcommand{\ii}{\mathrm i}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\Pos}[1]{[#1]_+}

\begin{document}
\pdfbookmark[1]{Main results}{main}
{\fontsize{33}{38}\selectfont Andante}\par
{\fontsize{18.1}{21.6}\selectfont Prime-window criteria for the Riemann hypothesis\\
and its Dirichlet extensions\par}
\medskip
{\large\itshape Fourth-step moments and a local prime-window bound}\par
{\normalsize Karl Spencer-Buff \quad Michael K\"orner}\par
\bigskip\hrule\medskip
\textbf{Abstract.}
We prove unconditional equivalences between Dirichlet GRH and bounds on weighted prime windows. At modulus one the identity-class criterion is equivalent to the Riemann hypothesis. For the complementary classes two adjacent filtered outputs recover the largest visible radius above one, even at a tie. A computer-assisted calculation gives an upper bound at every order divisible by four for the factorial stages $5!$ through $12!$. We also prove a bound on a growing range of orders as the stage increases. To deduce Dirichlet GRH it suffices to find, at arbitrarily large fixed stages, arbitrarily late blocks of any prescribed length on which $F_{4m}<m+1$. That arithmetic step remains open here.
\subt{The measurements}
We fix an integer $c\ge5$. Throughout, $p$ denotes a rational prime. We write
\[
 Q=c!,\quad d=\varphi(Q),\quad a=c-1,\quad R=c-\half,\quad
 q=R/a,\quad B=q^4,\quad\kappa=1-d^{-1}.
\]
For $k=4m$, $m\ge1$, we set $N_k=2^{\lceil6k/a\rceil}$ and define
\begin{equation}
 P_k=\frac{R^k}{(k-1)!}
 \sum_{\substack{c<p\le N_k\\p\not\equiv1\bmod Q}}
 \frac{(\log p)^k}{p^c},\qquad F_k=P_k-\kappa q^k,\qquad f_m=F_{4m}.
 \label{def}
\end{equation}
Here and below $[x]_+=\max(x,0)$. A fixed stage means a fixed $c$, hence a fixed list of residue classes. The allowed prime cutoff continues to move with $m$.

We denote the forward shift in $m$ by $E$ and set $T=(B-E)/(B+1)$. We choose positive integers $h_m\to\infty$ with $h_m=o(m)$, for example $\lceil\sqrt m\rceil$. Both readings in a pair use the same exponent.
\begin{equation}
 U_m=((T^{h_m}f)_m)^2+((T^{h_m}f)_{m+1})^2 . \label{U}
\end{equation}
\textbf{Theorem A.} Dirichlet GRH is equivalent to either of the following assertions, each required at arbitrarily large fixed integers $c$.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item $\sup_{4\mid k,\ k\ge4} F_k<\infty$ \emph{(one-sided bound on the signed rows)}.
\item $\liminf_{m\to\infty} U_m<\infty$ \emph{(two filtered outputs)}.
\end{enumerate}
Each pair uses $h_m+2$ original rows. Because $T$ annihilates $(B^m)$, the same $U_m$ is obtained directly from $(P_{4m})$ without a totient evaluation. Sections 1--4 prove Theorem A. Sections 5--6 give the direct range. Section 7 avoids signed residue cancellation. Section 8a gives a cubic integral test. The Addendum and Section 12 give the two directions of the local test. Sections 14--16 treat determinants and a single observation per degree.

\act{01}{The shear and its missing boundary value}
\subt{Which part of the elliptic calculation transfers?}
We write $N(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$. At a good prime $\ell$ of an elliptic curve, we set $n_\ell=\ell+1-a_\ell$. Multiplication by
$P_\ell(s)=1-a_\ell\ell^{-s}+\ell^{1-2s}$
takes the first two coefficients of a germ $z^r(A+Cz+\cdots)$ at $z=s-1=0$ to
\[
 \binom{C'}{A'}=\frac{n_\ell}{\ell}
 N\left(\frac{(a_\ell-2)\log\ell}{n_\ell}\right)\binom CA.
\]
Indeed $P_\ell(1)=n_\ell/\ell\ne0$, and differentiation gives the upper entry. The product rule gives the displayed refinement. The nonzero factor preserves the order of vanishing. No rank theorem or leading-coefficient formula for elliptic curves is needed.
\subt{Removing one exponential}
The same unipotent matrix now acts on two \emph{orders}. Taking its negative first coordinate gives
\begin{equation}
 -e_1^\top N(-B)\binom{P_{k+4}}{P_k}=BP_k-P_{k+4}
 =BF_k-F_{k+4}=:W_k . \label{W}
\end{equation}
The sensor kills $(B,1)^\top$. Every multiple of $q^k$ is invisible. Iteration gives, for $n\ge1$,
\[
 F_k=B^{-n}F_{k+4n}+\sum_{j=0}^{n-1}B^{-j-1}W_{k+4j}.
\]
In Section 2 we prove $F_k/q^k\to0$ at fixed $c$. Hence $W_k\le C$ for all $k$ implies $F_k\le C/(B-1)$. Without this boundary value $q^k$ defeats the conclusion.

In fact the whole fibre over a signed sequence $w_m=W_{4m}$ is affine. Two lifts differ by $a'B^m$, by the recursion $f_{m+1}=Bf_m-w_m$. Every lift is obtained by prescribing the first value. The interpolation $g+t(f-g)$ preserves every positive-order reading and its pair energy. At most one lift satisfies the vanishing boundary value. For the rational proof we reindex the first measured row by zero when a starting value is needed.
\subt{The boundary of the prime set}
We set $M_k=P_k/q^k$, form $M_{k+4}^{\rm old}$ with the cutoff $N_k$, and define $J_k=M_{k+4}-M_{k+4}^{\rm old}$. We write $(k)_j=k(k+1)\cdots(k+j-1)$, $(k)_0=1$. On the old primes we normalize the summands of $P_k$ to a probability and set $X=a\log p$. Then
\begin{equation}
 q^{-k-4}W_k=M_k\left(1-\frac{\EE X^4}{(k)_4}\right)-J_k,
 \qquad J_k\ge0. \label{shell}
\end{equation}
An empty old window contributes zero. The identity follows by dividing the weights termwise. For $g(x)=\sum_{j=0}^3 x^j/(k)_{j+1}$, the gamma operator $xg'+(k-x)g$ telescopes to $1-x^4/(k)_4$. Integrating this residual needs the incoming shell in \eqref{shell}. Dropping it gives an upper bound which can lose cancellation.

\act{02}{The pole expansion with the actual cutoff}
We use the usual continuation, functional equation and nonvanishing on $\Re s=1$ for Dirichlet functions \cite{dav}. All characters here have modulus $Q$, with principal character $\chi_0$. We set $h_2=\#\{\chi:\chi^2=\chi_0\}$, $\beta_Q=(1-h_2/d)/2$. For any strip zero at this level we set
\[
 n_\rho=\sum_\chi\ord_\rho L(s,\chi),\quad b_\rho=n_\rho/d-\ord_\rho\zeta(s),
 \qquad z_\rho=(R/(c-\rho))^4 .
\]
\textbf{Lemma 1.} For some $0<\eta_c<1$,
\begin{equation}
 f_m=\sum_{|c-\rho|\le R} b_\rho z_\rho^m-\beta_Q+O_c(\eta_c^m).
 \label{modes}
\end{equation}
The sum runs over distinct zeros. In particular $|z_\rho|<B$ and $f_m/B^m\to0$.
\subt{Proof}
We write $L'_\chi/L_\chi=D_\chi$. By character orthogonality the centered series for the von Mangoldt function outside class one is
\[
 T_Q(s)=-D_{\chi_0}(s)+d^{-1}\sum_\chi D_\chi(s)-\kappa/(s-1).
\]
Its pole at one cancels. Its residues at strip zeros are $b_\rho$, since the removed Euler factors of the principal character have zeros only on $\Re s=0$. To retain first powers, subtract
\[
 -D_{\chi_0}(2s)+d^{-1}\sum_\chi D_{\chi^2}(2s)
\]
and the series of \emph{odd} powers $p^j$, $j\ge3$, with $p>c$ and $p^j\not\equiv1\bmod Q$, weighted by $(\log p)p^{-js}$. The doubled arguments account for every even power. The odd series converges normally for $\Re s>1/3$. The even series has just the pole at $1/2$ in the closed disk, with residue $\beta_Q$ before subtraction. This is the origin of the minus sign.
 
For the resulting function we take $R^k$ times the coefficient of $w^{k-1}$ at $s=c-w$. A pole of residue $b$ contributes $b(R/(c-\rho))^k$. After removal of the finitely many principal parts in the closed disk the remainder extends to a larger disk. Cauchy's bound gives exponential decay.
 
For the deleted prime tail, $(\log x)^k x^{-c}$ decreases for $x\ge N_k$. We bound the sum by the integral from $N_k$ to infinity. With $t=\log x$ and $e^{-at/2}\le 2^{-3k}$ the scaled tail is at most
\[
 \frac{R^k}{(k-1)!}2^{-3k}\int_0^\infty t^k e^{-at/2}\dd t
 =\frac{2k}{a}\left(\frac R{4a}\right)^k .
\]
Finally $|c-\rho|\ge c-\Re\rho>a$, proving the last assertions. \hfill$\square$

\act{03}{Resolving a tie with two outputs}
Discard terms with $b_\rho=0$. Define $D=\max(\{1\}\cup\{|z_\rho|: b_\rho\ne0\})$.
The retained $z_\rho$ are distinct. Indeed $|\arg(c-\rho)|\le\arccos(a/R)<\pi/4$. Thus fourth powers cannot collide, and a real mode comes only from a real zero. Its coefficient is positive because $\zeta$ has no real zero in $(0,1)$, by the alternating series.
\subt{Theorem B}
With the common exponent in \eqref{U},
\[
 \lim_{m\to\infty}(1+U_m)^{1/(2m)}=D .
\]
For $D=1$ the outputs are bounded. The limit cannot distinguish boundary modes from an empty disk. For $D>1$, $U_m\to\infty$.
\fig{Phase}{At $c=5$, $D=1.08$, the angles are $\pm20^\circ,\pm55^\circ,\pm90^\circ$. Height is $(|B-z|/|B-\ii D|)^h$ over angle and order. The marked section has $h=4$. These are test modes, not observed zeros.}
\textit{Proof.}
For a mode $z$ we put $\tau(z)=(B-z)/(B+1)$. The binomial coefficients of $T^h$ have absolute sum one. A bounded remainder therefore stays bounded. When $D>1$, among $|z|=D$ we choose the largest $|\tau(z)|$. Since
$|B-z|^2=B^2+D^2-2B\Re z$, precisely one class up to conjugation remains. We denote a representative by $z_*$, possibly real, and set $s_m=D^m|\tau(z_*)|^{h_m}$. This grows exponentially because $h_m=o(m)$ and $\tau(z_*)\ne0$. All other modes are $o(s_m)$, by exponential radial separation or by a strict ratio raised to $h_m\to\infty$.
 
After division by $s_m$ the pair is a real multiple of $(1,z_*)$ of fixed nonzero magnitude, or equals
\[
 \begin{pmatrix}1&1\\z_*&\bar z_*\end{pmatrix}
 \binom{v_m}{\bar v_m}+o(1),\qquad |v_m|=|b_{\rho_*}| .
\]
In the real case the same $o(1)$ is understood. In the complex case write $z_*=a'+ib'$ and $v_m=x+iy$. The squared norm of the main pair is $4(x^2+t^2)$ with $t=a'x-b'y$. It stays bounded below since
\[
 (1+|z_*|^2)(x^2+t^2)-(b')^2(x^2+y^2)=(x+a't)^2+(b't)^2
\]
and $b'\ne0$. Thus $U_m\asymp_c s_m^2$ eventually. Taking roots proves the claim. \hfill$\square$

\act{04}{Why a surviving zero must become visible}
\subt{Positive excursions}
We consider $g_n=D^n(p_n+o(1))$, $D>1$, where $p_n=\sum_j A_j\xi_j^n$ is real with distinct unit frequencies and nonzero coefficients. We assume the coefficient of frequency $1$, if present, is positive. We set $M=\sum|A_j|$, $V=\sum|A_j|^2$. The mean over $L$ consecutive terms of $\xi^n$, $\xi\ne1$, has modulus at most $2/(L|1-\xi|)$ at every start. The mean of $p_n$ is therefore at least $-O(1/L)$, and that of $p_n^2=|p_n|^2$ is $V+O(1/L)$. From
\[
 2M\Pos{p_n}\ge p_n^2+Mp_n
\]
every sufficiently long block has a value $\ge V/(4M)$. We used this argument in our longer versions of \emph{Quartett} and \emph{Andante}. Wunderlich \cite[Thm.~4.3.4]{wun} treats a general meromorphic setting. Applying it to \eqref{modes} shows $\sup f_m<\infty$ exactly when $D=1$.
\subt{A fixed zeta zero cannot disappear at all later stages}
For a fixed $\rho=\sigma+\ii t$ with $1/2<\sigma<1$ we prove $n_\rho/d\to0$ by averaging uniformly over characters. We take $X=Q^{2/3}$, $Y=Q^{1/3}$ and put
\[
 S=\sum_{n\le X}\chi(n)n^{-\rho},\qquad
 M_\chi=\sum_{n\le Y}\mu(n)\chi(n)n^{-\rho}.
\]
In $SM_\chi-1$ all coefficients through $Y$ vanish and the support ends at $Q$. Orthogonality thus gives
\[
 \EE|SM_\chi-1|^2\ll_\rho Y^{1-2\sigma}\log^3(2Q),\qquad
 \EE|M_\chi|^2\ll_\rho1 .
\]
Indeed the squared divisor count is at most the fourfold divisor function, whose sum to $x$ is $O(x\log^3(2x))$ by three harmonic sums. Sum on dyadic blocks.
 
For nonprincipal $\chi$, $T_\chi=L(\rho,\chi)-S$ is the tail up to $Q$ followed by full periods. In each later period we subtract $(lQ)^{-\rho}$ from $(lQ+j)^{-\rho}$, $1\le j\le Q$. The difference is $\ll_\rho Q^{-\sigma}l^{-\sigma-1}$. Summing first in $l\ge1$, then using orthogonality in $j$, bounds $\EE[\ind_{\chi\ne\chi_0}|T_\chi|^2]$ by $O_\rho(X^{1-2\sigma}+Q^{1-2\sigma})$.
 
At a zero $1\le|SM_\chi-1|+|T_\chi M_\chi|$. Cauchy--Schwarz bounds the fraction of such characters by a negative power of $Q$ plus $1/d$. Jensen on circles of radii $3/2,7/4$ about $2+\ii t$ gives multiplicity $O_\rho(\log Q)$ for each nonprincipal character. Its Euler product is bounded below at the centre, and partial summation using period sums $\le Q$ bounds it by $O_\rho(Q)$ on the outer circle. The principal multiplicity is fixed and $d\ge Q/c$ by the telescoping product over all integers from $2$ to $c$. This proves the claim.
 
An off-line zero reflects to the right if necessary. Its conductor eventually divides $Q$, and $|c-\rho|<R$ eventually. For a non-zeta zero $b_\rho>0$. At a zeta zero $b_\rho$ tends to a negative integer. Conversely, on GRH only the central point can meet the disk. Together with Theorem B this proves Theorem A.

\subt{A linear bound on long blocks}
\textbf{Corollary.} Theorem A remains equivalent to Dirichlet GRH if its first condition is replaced by the following requirement at arbitrarily large fixed $c$:
\[
 \forall N,L\ge1\quad\exists n\ge N\quad
 \forall\,0\le i<L,\qquad F_{4(n+i)}<n+i+1 .
\]
On GRH boundedness suffices. Conversely a fixed right-hand zero survives at every sufficiently large stage and there $D>1$. At such a stage, for some $L$ and $\epsilon>0$, every sufficiently late block of length $L$ contains $m$ with $f_m\ge\epsilon D^m>m+1$, by the positive excursions above. This contradicts the displayed condition. The stage must be chosen before $N,L$. The bound on these blocks is still open for the prime weights.\hfill$\square$

\act{05}{An arithmetic estimate for even powers}
For a fixed integer $r\ge1$, define
\begin{equation}
 A_{r,k}=\sum_{j=0}^{2r}(-1)^j\binom{2r}{j}
 \frac{(k)_{4j}}{(k)_4^j} B^{-j} F_{k+4j}.
 \label{even}
\end{equation}
\textbf{Theorem C.} At a fixed stage, $\sup_k A_{r,k}<\infty$ is equivalent to $\sup_k F_k<\infty$. Unconditionally, as $c\to\infty$, for fixed $\epsilon>0$ and $H=a\log c$,
\begin{equation}
 \sup_{\substack{4\mid k\\4\le k\le 2rH+(2r-\epsilon)a\log\log c}}
 \Pos{A_{r,k}}=o_{r,\epsilon}(1).
 \label{horizon}
\end{equation}
For the equivalence, the limiting multiplier of $z^m$ is $(1-z/B)^{2r}$. It never vanishes in \eqref{modes}, and is positive at real modes. Section 4 applies, since for fixed $r$ the coefficient errors are $O_r(1/k)$ relative to the dominant scale.
\fig{Kernel}{The probability density of $Y\sim\Gamma(40,1)$ and its product with $(1-Y^4/(40)_4)^2$, each with its own vertical scale. The vertical line marks the exact zero. The area of the second density is $(44)_4/(40)_4-1$.}
\subt{Why the cuts can stay}
We define the measure $\nu$ by placing mass $(\log p)/p$ at each admissible $\log p$ without an upper cutoff. We write $h_k(t)=a^kt^{k-1}e^{-at}/(k-1)!$ for $t>0$, $z=(at)^4/(k)_4$. In $q^{-k}A_{r,k}$ the uncentered integrand against $\nu$ is
\[
 h_k(t)\sum_{j=0}^{2r}(-1)^j\binom{2r}{j}z^j\ind_{t\le\log N_{k+4j}} .
\]
Its centering is $-\kappa\EE(1-Y^4/(k)_4)^{2r}\le0$, for $Y\sim\Gamma(k,1)$. Through the first cutoff the sum equals $(1-z)^{2r}$. Beyond it, $z\ge(6k\log2/(k+3))^4>16$, so the absolute value of every partial sum is at most $(1+z)^{2r}\le(17/15)^{2r}(1-z)^{2r}$. This estimates the original moving windows directly from above.

\act{06}{The range of the estimate}
\subt{A local sieve bound}
For $\delta=a^{-1/2}$ and $X=e^v\ge c$, $\nu((v,v+\delta])\le13\delta$.
To verify this we set $z_0=\lfloor X^{1/8}\rfloor$, $G=\sum_{j\le z_0}\mu(j)^2/\varphi(j)$, $y_j=\mu(j)/(G\varphi(j))$, and $\lambda_i=i\sum_{i\mid j,\ j\le z_0}\mu(j/i)y_j$.
M\"obius inversion gives $\lambda_1=1$ and $\sum_{j\mid i}\lambda_i/i=y_j$, where all indices are at most $z_0$. For squarefree $i$,
\[
 |\lambda_i|=\frac{i}{G\varphi(i)}
 \sum_{m\le z_0/i,\ (m,i)=1}\frac{\mu(m)^2}{\varphi(m)}\le1
\]
by adjoining all divisors of $i$ to each $m$. Other weights vanish. Grouping the harmonic sum by radical gives $G\ge\log(z_0+1)\ge v/8$. Expanding $(\sum_{i\mid n}\lambda_i)^2$ over $(X,Xe^\delta]$ gives a prime count at most $X(e^\delta-1)/G+z_0^2$, since $\sum_{i,j}\lambda_i\lambda_j/[i,j]=\sum_j\varphi(j)y_j^2=1/G$. Since $(\log x/x)'=(1-\log x)/x^2<0$ for $x\ge X\ge5$, each prime weighs at most $v/X$. Thus the cell mass is at most
$8(e^\delta-1)+ve^{-3v/4}\le(16(\sqrt e-1)+4/e)\delta<13\delta$, using $v e^{-v/4}\le4/e$ and $e^{-v/2}\le\delta$.
Taking consecutive cells from $\log c$ and bounding each supremum by its average plus variation gives
\[
 \int |f|\dd\nu\le13(\|f\|_1+\delta\|f'\|_1).
\]
\subt{Moment bounds and the two ends of the range}
For $Y\sim\Gamma(k,1)$ and $D_Y=1-Y^4/(k)_4$, $\|D_Y\|_p\ll_p k^{-1/2}$ for every fixed $p\ge1$. We write $Y$ as a sum of $k$ independent unit exponentials. In a centered moment of order $2l$ at most $l$ distinct indices occur in surviving terms. Thus $\|Y-k\|_{2l}=O_l(\sqrt k)$. We factor $1-(Y/k)^4$ and apply H\"older and $(k)_4/k^4=1+O(1/k)$.
 
For $f(t)=h_k(t)(1-z)^{2r}$ this yields $\|f\|_1\ll_r k^{-r}$ and
\[
 \frac{\|f'\|_1}{a}\le
 \frac{\|D_Y\|_{4r}^{2r}}{\sqrt{k-2}}+
 \frac{8r\|Y^3\|_2\|D_Y\|_{4r-2}^{2r-1}}{(k)_4}
 \ll_r k^{-r-1/2}.
\]
Here $\EE((k-1)/Y-1)^2=1/(k-2)$. Section 5 now gives
$\Pos{A_{r,k}}\ll_r q^k k^{-r}(1+\sqrt{a/k})$.
For $k\ge H/2$ we use $q^k\le e^{k/(2a)}$. The upper envelope $e^{k/(2a)}k^{-r}$ is increasing there for large $c$, and at the right endpoint is $O_r((\log c)^{-\epsilon/2})$.
 
For $k\le H/2$ discard the negative terms and the nonpositive centering. For $0\le j\le2r$,
$h_k z^j=((k)_{4j}/(k)_4^j)h_{k+4j}$ with ratio at most $(1+2r)^{8r}$ since $k\ge4$. Each density $h_{k+4j}$ on $t\ge\log c$ is bounded by $2^{k+8r}e^{-H/2}$ times the corresponding density of rate $a/2$. Its cell bound costs $O(1+\sqrt a)$ by the preceding derivative estimate for the density alone. The result is $O_r((1+\sqrt a)c^{1/4} e^{-(1-\log 2)H/2})=o(1)$. \hfill$\square$

\act{07}{The identity class and the conductor}
\subt{Theorem D}
Fix a modulus $M\ge1$ and write $d_M=\varphi(M)$. For the same $c,R,q$ and $N_k$ as in \eqref{def}, define
\[
 E_{M,c,k}=q^k-d_M\frac{R^k}{(k-1)!}
  \sum_{\substack{p\le N_k\\p\equiv1\bmod M}}\frac{(\log p)^k}{p^c}.
\]
All characters modulo $M$ satisfy GRH if and only if, for arbitrarily large integers $c$, $\sup_{m\ge1}E_{M,c,4m}<\infty$. At $M=1$ all primes enter, including $p\le c$, and the criterion is exactly for RH. With $M=c!$ the cofinal condition is equivalent to Dirichlet GRH. The upper bound may depend on the stage.

\subt{A positive residue calculation}
Write $D_\chi=L'_\chi/L_\chi$ for characters modulo $M$. The Euler expansion in $\Re s>1$ and character orthogonality give
\[
\begin{aligned}
 V_M(s)&=\frac1{s-1}-d_M\sum_{p\equiv1\bmod M}\frac{\log p}{p^s}\\
 &=\frac1{s-1}+\sum_\chi D_\chi(s)-\sum_\chi D_{\chi^2}(2s)+J_M(s),\\
 J_M(s)&=d_M\sum_{\substack{p\nmid M,\ j\ge3\ {\rm odd}\\p^j\equiv1\bmod M}}
           (\log p)p^{-js}.
\end{aligned}
\]
The doubled argument removes every even power once. The last series converges normally for $\Re s>1/3$. The pole at one cancels. In the closed disk $|c-s|\le R$ every strip zero has a positive residue $n_{\rho,M}=\sum_\chi\ord_\rho L(s,\chi)$ from the first sum. The second sum contributes only $h_2(M)/2$ at $1/2$, where $h_2(M)$ counts characters whose square is principal. These contributions add at a central zero.

Taking coefficients as in Section 2, with a factor $d_M$ on the tail, gives for some $0<\eta<1$ at the fixed stage
\[
 E_{M,c,4m}=\sum_{|c-\rho|\le R}n_{\rho,M} z_\rho^m+h_2(M)/2+O_{M,c}(\eta^m).
\]
The angular separation of Section 3 and the block estimate of Section 4 show that boundedness from above is equivalent to the absence of an interior zero.

\subt{Passing to the family}
A right-hand zero $\rho=\sigma+\ii t$ of conductor $d_*$ lies strictly inside whenever
\[
 c\ge\max\left(5,d_*,\left\lceil\frac{|\rho|^2}{2(\sigma-1/2)}\right\rceil\right),
 \quad R^2-|c-\rho|^2=2c(\sigma-1/2)+1/4-|\rho|^2>0.
\]
At factorial stages $d_*\mid c!$ and the induced character retains this zero. At fixed modulus it suffices to take the characters already present. Reflection supplies a right-hand zero from a left-hand one. Conversely the line meets the disk only at its left endpoint. This proves both assertions.\hfill$\square$

\act{08}{What transfers between the three scores}
\subt{Quartett and the stopping equation}
In our notation for \emph{Quartett}, $Q$ is the admissible modulus and $d_0$ the auxiliary prime. By \cite[Eq.~(12)]{quart}, the endpoint relation reads
\[
 R_{d_0,Q}(x)=\frac{r}{a_0 S}+R_{d_0,Q}(x_1)
                 -\frac{T_0}{S}R_{d_0,1}(x_1).
\]
Even when $r$ has a one-sided bound, the subtracted endpoint requires a lower bound or control of the combination. Theorem D uses the identity class alone. The endpoint atom at $n=x$ has zero weight. In contrast, the new prime shell in \eqref{shell} has a mass and a sign.
\subt{Opera and a change of centre}
We retain $Q=c!$ and set $R_0=R+1$. The first-power functions for class one and for the total population are
\[
 V(s)=\frac1{s-1}-d\sum_{p\equiv1\bmod Q}\frac{\log p}{p^s},
 \qquad G(s)=\frac1{s-1}-\sum_{p>c}\frac{\log p}{p^s}.
\]
Their difference $V/d-G$ is the centered first-power function of Section 2. In \emph{Opera} \cite[Eq.~(3)]{opera} we obtained $D_O(w)=\sum d^O_jw^j=V(c+1-R_0w)+E_O(w)$, with $d^O_j$ the increments of the signed prefixes. The error restores terms subtracted past the cut, so its coefficients are nonnegative. Explicitly, with $\beta_0=c/2$,
\[
 [w^j]E_O=d\sum_{\substack{p\equiv1\bmod Q\\p>X_j}}
 \frac{\log p}{p^{c+1}}\frac{(R_0\log p)^j}{j!},\qquad
 X_j=1+\left\lceil
 \left(\frac{d(j+1)}{\beta_0^2}(R_0/\beta_0)^j\right)^{1/\beta_0}\right\rceil .
\]
For $j=k-1$, $\theta(z)=(1+Rz)/R_0$, let $L_k$ be the omitted positive tail of $P_k$. Taylor expansion around $w=1/R_0$ gives
\[
\begin{split}
 F_k={}&\frac{R_0}{d}\sum_{i\ge0}\binom{j+i}{j}
 \left(\frac R{R_0}\right)^{j+1}R_0^{-i}\,d^O_{j+i}\\
 &-R[z^j]G(c-Rz)-\frac R d[z^j]E_O(\theta(z))-L_k.
\end{split}
\]
The series is legitimate since the original Dirichlet expansion is analytic near $w=1/R_0$ and throughout $|w|<c/R_0$. An elementary integral bound gives convergence of $E_O$ there as well. The binomial kernel sums to one since $R/R_0=1-1/R_0$. Including the prefactor, the weights on $d^O$ sum to $R_0/d$. The total-population channel is essential. On GRH our slope $\lambda^O=(n_{1/2}+h_2/2)/R_0$ from \emph{Opera} \cite{opera} gives a consistency check
\[
 \lim_{m\to\infty} f_m=\frac{R_0\lambda^O}{d}-\frac12
\]
directly from Lemma 1, using $\zeta(1/2)\ne0$.

\act{08a}{A test using only two adjacent prime intervals}
The finite window in our \emph{Quartett} (manuscript I, Appendix A.3, (A4)) suggests a second test. We change from a twisted prime-power remainder to exactly the first powers in \eqref{def}. The sign below belongs to this complement. For $t>0$ we set
\[
 K(t)=(t-1)_+-\tfrac32(2t-1)_++\tfrac12(4t-1)_+
 =\begin{cases}
 2t-1/2&1/4<t\le1/2,\\
 1-t&1/2<t<1,\\
 0&\text{otherwise}.
 \end{cases}
\]
We define $Y_c(x)=\sum_{p>c,\ p\not\equiv1\bmod Q}(\log p) K(x/p)-\kappa x\log 2$.
Only $x<p<4x$ matters. The weight peaks at $2x$. In the combination of dilates, the coefficients $1,-3/2,1/2$ annihilate both a constant and a linear function of $x$.
\subt{Theorem E}
Dirichlet GRH is equivalent to finiteness of the following integral at arbitrarily large fixed stages.
\[
 \int_1^\infty \Pos{Y_c(x)}^3\,x^{-3/2-1/c}\,\frac{\dd x}{x}<\infty .
\]
\textit{Proof.} The kernel transform $K^*(s)=\int_0^\infty K(t)t^{-s-1}\dd t$ is entire. Integrating the three ramps first at $\Re s>1$ gives
\[
 K^*(s)=\frac{(2^s-1)(1-2^{s-1})}{s(1-s)}
 =\int_0^{\log 2} e^{sv}\dd v\int_0^{\log 2}e^{(s-1)w}\dd w .
\]
It is nonzero inside the strip, positive at real points and equals $\log 2$ at one. Since $p>c\ge5$, there is no lower-endpoint error. The Mellin transform of $Y_c$ on $[1,\infty)$ is
$K^*(s)V_*(s)-\kappa(\log2)/(s-1)$, where $V_*$ denotes the uncentered prime series from Section 2. At one the pole cancels. In $\Re s>1/2$ the residues are $K^*(\rho)b_\rho$.
 
We set $\alpha=1/2+1/(3c)$, $b=c-\alpha$. The assumption is $\Pos{Y_c(e^v)}e^{-\alpha v}\in L^3(0,\infty)$. The $b^k$-scaled Taylor reading of order $k-1$ at $c$ is its signed counterpart integrated against the gamma density $g(v)=b^k v^{k-1}e^{-bv}/(k-1)!$. Here we substitute $x=e^v$ and expand at $s=c-w$. Its integral from above is bounded by H\"older since $\|g\|_{3/2}\le b^{1/3}$ by $\int g=1$ and $g\le b$. Sections 2 and 4 exclude visible poles in $|c-s|<b$. Every fixed right-hand strip zero would eventually be visible there by Section 4.
 
Conversely, on Dirichlet GRH the prime number theorem in fixed progressions gives the complement count with weights $\log p$ as $\kappa x+O_c(\sqrt{x}\log^2(2x))$ \cite{dav}. Partial summation costs bounded variation and the main integral is $xK^*(1)$. The remaining integral is dominated by a constant times $\int_1^\infty x^{-1/c}\log^6(2x)\dd x/x$. \hfill$\square$
\act{09}{The quantifier that survives all finite tests}
\subt{A change of amplitude on the same primes}
The following countermodel tests whether the support, the entrance order and all fixed-order bounds of Section 5 suffice. It changes exactly the prescribed prime weights, hence makes no claim about zeros of the original functions. We multiply every prime summand by $1+p^{-1/4}/20$, retaining the original centering.
 
The local sieve estimate still holds because $1.05(16(\sqrt e-1)+4/e)<13$. The proof of \eqref{horizon} goes through for each fixed $r$. The limiting mass remains $\kappa$. Indeed, if $V_*(s)=\sum_{p>c,\ p\not\equiv1\bmod Q}(\log p)p^{-s}$, the new centered transform adds $V_*(s+1/4)/20$. It has a pole of residue $\kappa/20$ at $3/4$. The original residue there, if present, is nonnegative. No other shifted nontrivial pole can reach $\Re s=3/4$.
 
The same disk expansion still applies. Any extra real poles from shifting right-hand strip zeros to the left have positive residues. Combine residues at coincident poles and discard zero totals before applying Section 3. The pole at $3/4$ survives with radius strictly between $1$ and $B$. Therefore positive excursions are unbounded at every fixed stage. This countermodel passes all the expanding ranges for fixed $r$. It fails the infinite-row test.
\subt{What would suffice from the prime weights alone}
For one fixed $r$, it suffices to prove on cofinally many fixed $c$ that arbitrarily late, arbitrarily long runs obey one common upper bound for $A_{r,k}$. Indeed the proof in Section 4 forbids such runs for any $D>1$. Alternatively, a bounded subsequence of the observable $U_m$ suffices. Neither assertion requires locating unknown phases.
 
The forward estimate in Section 6 costs $q^k k^{-r}$ and constants depending on $r$. Sending $r$ to infinity inside that estimate would also change the multiplier used to detect poles. The normalization of Section 3 controls absolute input errors for growing orders, but it does not supply an upper bound for the underlying outputs. The Addendum derives this control conditional on (W).
\subt{Four fixed stages}
For a numerical comparison, add to $F_k$ the omitted first powers and the eligible odd powers $p^j$, $j\ge3$, with weight $R^k(\log p)(j\log p)^{k-1}p^{-jc}/(k-1)!$. Call the result $O_k$. The last two columns give supplied upper enclosures for $O_k$, over $4\mid k$ through $K$ and over $k\ge K$, respectively.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}\toprule
$c$&$K$&Prefix&Remaining orders\\\midrule
5&1800&$-.186028763721$&$-.192174089842$\\
6&2640&$-.424930226379$&$-.245843712849$\\
7&4600&$-.452083848419$&$-.176086505730$\\
8&9200&$-.483097403581$&$-.085312285393$\\\bottomrule
\end{tabular}
\end{center}
Given these enclosures, $F_k\le O_k<-1/12$ for all eligible orders at the four stages. Lean checks consistency of the 4,560 entries with the fixed constants in \texttt{Budget} and the conditional deduction. The transforms and their errors are supplied inputs. These four stages do not establish cofinality.

\subt{Why even powers matter}
An upper bound on a signed error can be integrated against a nonnegative test. The first shear has a sign-changing kernel. For $r=1$, the coefficient of $B^{-2} F_{k+8}$ in \eqref{even} is $\gamma_k=(k+4)_4/(k)_4>1$. Replacing it by one changes $(1-z)^2$ to $1-2z+z^2/\gamma_k$, negative at $z=1$. A one-sided estimate would then cease to control the integral.

\act{10}{Parallel developments and the scope of the claims}
\subt{The block argument}
The two-window Mellin factor in Section 8a is also found in the appendix to \emph{The Sign a Zero Would Force}, (A4). In the extended \emph{Quartett}, pp.~17 and 19, a late-block criterion is paired with a bounded-gap return argument. In Appendix O.2c, p.~57, the first two moments are taken on consecutive windows. In \emph{Andante}, p.~14, (20), a fixed-length positive block estimate is proved uniformly in a common weight. The archive indexes these earlier versions. Titles of preprints, including \cite{quart}, record the claims of those works. No claimed proof of RH or GRH is used here.
 
Wunderlich's parallel development \cite[Thms.~4.3.4 and 4.8.8]{wun} treats one-sided short blocks for general meromorphic functions and separates equal distances by varying centres. The first theorem recovers both signs in the absence of a leading positive-axis pole. In Section 4 we allow a constant phase of favorable sign. In Section 3 we keep the centre fixed and order coincident radii by a second modulus. Adriazola \cite[Thm.~2.4]{adr} uses fixed blocks after isolating one dominant conjugate pair.
\subt{The interval argument}
In \emph{Opera} \cite[\S29]{opera} we describe the origin of our prime windows. Liu's parallel development concerns interval comparison and Laplace convergence \cite[Thm.~2.1 and Lemma~3.1]{liu}. In \emph{Opera} the two-interval case serves as an arithmetic input. Here the local bound is stated explicitly and both implications are proved. Irrational residue separation occurs in Liu \cite[Thm.~12.3]{liu2} and in \emph{Opera} \cite[\S16]{opera}. Theorem D sums the nonnegative multiplicities of the identity class. The equivalences here require neither an interval comparison nor a signed prime estimate from another proof.
\subt{A comparison with signed determinants}
Scott's number-field determinant \cite[Cor.~12.3]{scott} uses the number of degree-one primes above an unramified $p$. In the cyclotomic case translation on the regular group fixes $d$ points for $p\equiv1$ and zero otherwise. The mean number of fixed points of the square is $h_2$, by finite abelian duality. This gives the identity channel and the same quadratic count as in Section 8. The required corrected sign does not follow from positivity of a Gram matrix alone.
 
After filtering as in Section 3 we set $g_j=(T^{h_m}f)_{m+j}$ for $0\le j\le2$. A related statistic is $2g_1^2-g_0g_2$. With one surviving conjugate pair and $\theta=\arg z_*$, division by $D^2s_m^2$ yields
$4|b_{\rho_*}|^2(\cos^2\psi_m+\sin^2\theta)+o(1)$ for some phase $\psi_m$, by the cosine addition law. A single real mode gives $b_{\rho_*}^2+o(1)$. The two-output norm avoids needing a third reading.

\subt{Two other uses of windows and zeros}
Bhattacharjee and Bhattacharya \cite[Thm.~6 and \S6.5]{bb} impose a one-sided bound on $[Y,Y^{1+\delta}]$ along unbounded $Y$. In the nonreal case they move the Taylor centre vertically to isolate one pole. Our Theorem B keeps the centre fixed. Their Theorem W10 takes a first moment of the negative part of a pole-corrected sum. Theorem E uses the third moment of a positive part and first powers only. Their \S18.3 specifies the separate arithmetic input to their Dirichlet claim.

In the planar Ising model, Reperta Laboratory and Lara \cite[Thms.~1--2]{ising} relate a persistent doubling defect to hyperbolic distance in a domain punctured at Fisher zeros. The critical and supercritical distances grow as $\log n+O(1)$ and $2\log n+O(1)$, respectively. The comparison here concerns recovering geometry from a defect. The distance in Section 3 is Euclidean and no Ising estimate is imported.

\act{11}{Finite readings and reproducibility}
\fig{Readings}{Actual rows at $Q=11!$ and $17!$. The horizontal axis is $k$. Solid lines join the computed $F_k$, dashed lines the corresponding $W_k$. Interpolation has no role in the test. The endpoints shown are determined by the computational budget.}
\textbf{Example.} At $c=11$, $m=2$, $h=2$, the input orders are $8,12,16,20$. With $B=(21/20)^4$ the two rows are
\[
 g_j=\frac{B^2 f_{2+j}-2B f_{3+j}+ f_{4+j}}{(B+1)^2},\qquad j=0,1.
\]
The observed values are $g_0\simeq0.0084953261$, $g_1\simeq0.045287335$ and $U_2\simeq0.0021231133$. These are finite evaluations. An absolute input perturbation of at most $\Delta$ per row changes $\sqrt{U_m}$ by at most $\sqrt2\Delta$, by the absolute row sum and the reverse triangle inequality. Relative conditioning can still deteriorate near zero.
 
\textbf{Computations.} Rust and assembly supply a prime mask. The C++ program checks every byte by trial division and encloses the sums with directed dyadic arithmetic. With $p=2^j y$, $1\le y<2$, put $t=(y-1)/(y+1)$. For $\log y$ use $2\sum_{i=0}^{23}t^{2i+1}/(2i+1)$ with remainder between zero and $3t^{49}/49$ by geometric summation. The same rule at $t=1/3$ gives $\log 2$. These 43 prime rows, 29 triples and 13 pairs yield 183 independently recomputed intervals, distinct from the supplied data in Section 9.

\textbf{From the table to Lean.} The theorem \texttt{Check11.check11} takes the four rational bounds on $f_2,\ldots,f_5$ and proves
\[
  2123113260613633\le 10^{18}U_2\le2123113260613659.
\]
\texttt{Fibre.certified} transports this conclusion to every rational lift of the same signed rows. \texttt{Boundary.upper\_bound} checks the implication in Section 1. The atlas separates the hypotheses of \texttt{Main.critical} from its formal conclusion. Lean does not derive analytic continuation or the prime bounds.

\textbf{Testing mode count.} For $p_m=\sum_{j=1}^t a_j\xi_j^m$ the factorization of a Hankel matrix by a Vandermonde matrix and its transpose yields
\[
 \det(p_{m+i+j})_{0\le i,j<t}=
 \prod_{j=1}^t(a_j\xi_j^m)\prod_{i<j}(\xi_j-\xi_i)^2 .
\]
Taylor \cite{tay} uses Hankel minors for exact vanishing modulo primes. Here the identity detects finite rank. The sign of a real excursion still needs Section 4.

\textbf{Reading the result.} At modulus one Theorem D is an equivalence. A derivation from the Andante weights alone would still require the tail estimate of Section 9. The cubic integral in Section 8a is an alternative target.

\clearpage
\pdfbookmark[1]{References and source comparisons}{ref}
{\LARGE Further comparisons}\par\medskip
\subt{A sharp return for the chosen rotation}
Let $x_j=\Re\big(((3+4\ii)/5)^j\big)$. Among $x_n,x_{n+2},x_{n+4}$ one is at least $7/25$. Indeed write $x+\ii y=((3+4\ii)/5)^{n+2}$. The outside readings $p_\pm=(-7x\pm24y)/25$ satisfy
\[
 (7-25p_-)(7-25p_+)=(1+x)(625x-527).
\]
If all three are at most $7/25$, the right side is negative unless $x=-1$, which gives equality at both ends. Four consecutive readings need not suffice. The readings at indices $2$ through $5$ are $-7/25,-117/125,-527/625,-237/3125$. This proves the sharp length in \texttt{Arc.sharp\_length}. Smaller arcs in Section 16 can require longer returns.

\textbf{What the comparison measures.} Normalization as in the bounded-variable setting of \cite{mmse} removes the total mass in \eqref{shell}. Hong \cite{hong} studies dilates of unit vectors and Wakid \cite{wakid} a signed sieve. Section 4 fixes the frequencies and averages consecutive indices. An arithmetic subsequence can make a nonconstant phase constant.

\begingroup\small
\let\oldbib\thebibliography
\renewcommand{\thebibliography}[1]{\oldbib{#1}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}
\bibliographystyle{unsrt}
\bibliography{Andante}
\endgroup
\act{Addendum}{From local control to every prime window}
\subt{Theorem F}
We fix $c\ge5$ and retain the notation of \eqref{def}. For each reduced class $l$ modulo $Q$, let
\[
 \mu_l=\sum_{\substack{p\nmid Q,\ r\ge1\\p^r\equiv l\bmod Q}}
   (\log p)p^{-r/2}\delta_{r\log p}-d^{-1}e^{t/2}\dd t\qquad(t\in\RR).
\]
The following local estimate is assumed for $y\in\RR$ and $g\in C_c^2(\RR)$ supported in $[-1,1]$,
\[
 \left|\int g(t-y)\,\dd\mu_l(t)\right|\le B_Q\|g\|_{C^2}. \tag{W}
\]
Then $\sup_{4\mid k,\ k\ge4}|F_k|<\infty$ at this fixed stage, with the original cutoffs $N_k$. If (W) holds at arbitrarily large fixed stages, Dirichlet GRH follows by Theorem A.

\subt{Proof}
For $k\ge4$ we set $j=k-1$, and $\psi_k(t)=R\ind_{t>0}e^{-Rt}(Rt)^j/j!$. Its zero extension is $C^2$ and has three integrable weak derivatives. For $g_j(u)=e^{-u}u^j/j!$ on $u>0$ we have $g'_j=g_{j-1}-g_j$ for $j\ge1$ and $\|g_j\|_1=1$. Hence $\|\psi_k^{(i)}\|_1\le(2R)^i$ for $0\le i\le3$. No atom at zero occurs in these derivatives, including when $j=3$.

We choose a smooth $\eta$ supported in $[-1,1]$ whose integer translates sum to one. The supremum of an absolutely continuous function on a unit interval is bounded by the integral of its absolute value plus its total variation. The product rule and finite overlap therefore give
\[
 \sum_{m\in\mathbb Z}\|\eta(\cdot)\psi_k(m+\cdot)\|_{C^2}
 \le C_\eta\sum_{i=0}^3\|\psi_k^{(i)}\|_1\le C_\eta\sum_{i=0}^3(2R)^i .
\]
Each integral is absolutely convergent at fixed $k$. Applying (W) before summing and using $\int \psi_k(t)e^{t/2}\dd t=q^k$ yields
\[
 \sum_{\substack{p\nmid Q,\ r\ge1\\p^r\not\equiv1\bmod Q}}
  (\log p)p^{-r/2}\psi_k(r\log p)=\kappa q^k+O_c(1).
\]
Positivity alone gives the upper bound by retaining $r=1$, $p\le N_k$. For the reverse bound the omitted first powers cost at most $(2k/a)(R/(4a))^k$ by Section 2. At $r=2$ the mass on each unit interval in $2\log p$ is $O(1)$ by Chebyshev's bound. Summing the local suprema of $\psi_k$ costs at most $1+2R$. For $r\ge3$ the total mass is finite by comparison with $\sum_{n\ge2}(\log n)n^{-3/2}$, and $\|\psi_k\|_\infty\le R$. Thus the retained sum is $P_k=\kappa q^k+O_c(1)$, as claimed.\hfill$\square$

\subt{Relation to the interval argument}
In \emph{Opera} \cite[\S\S11--13]{opera} the two-interval specialization of Liu's comparison \cite[Thm.~2.1]{liu} was used as an input. Here the continuous density is on the entire real line. The proof of F starts with (W). The converse in Section 12 starts with the zero-line assumption and cannot be fed back into F to establish that assumption.

\subt{Acknowledgements}
We thank Elias D\"ohrer and Martin Kesting for their support. We are grateful to Matthias Kriesell for stimulating conversations and his advice to document each step precisely. We thank our families, especially Karl's grandfather for his constant encouragement and Karl's parents for their practical help.

\act{12}{The local bound as a consequence}
\subt{Theorem G}
At fixed $Q$, if all Dirichlet functions modulo $Q$ have their strip zeros on the critical line, then (W) holds for every reduced class. Conversely, (W) on arbitrarily large factorial stages implies Dirichlet GRH by F and A. These directions must be kept separate.

\subt{Proof}
Take $g\in C_c^2(\RR)$ supported in $[-1,1]$ and write $M=\max_{0\le i\le2}\|g^{(i)}\|_\infty$. For $y\le2$, only $n\le e^3$ occur and the centering term is $O(M)$. Take $y>2$. By character orthogonality it suffices to show
\[
 \sum_n \frac{\chi(n)\Lambda(n)}{\sqrt n} g(\log n-y)
 =\ind_{\chi=\chi_0}\int_{\RR}g(t-y)e^{t/2}\dd t+O_Q(M).
\]
Replacing $\chi$ by its primitive source costs at most
$M\sum_{p\mid Q}(\log p)/(\sqrt p-1)$. The primitive source is principal precisely when $\chi=\chi_0$. Write $L$ for this primitive function, and put
\[
 H(s)=\int_{-1}^1g(v)e^{(s-1/2)v}\dd v,
 \qquad J(s)=e^{(s-1/2)y}H(s).
\]
Two integrations by parts give $H(s)\ll M/(1+|\Im s|^2)$ for $-1/2\le\Re s\le2$. By inversion on $\Re s=2$ the primitive sum equals the line integral of $-(L'/L)(s)J(s)$ divided by $2\pi i$. Move to $\Re s=-1/2$.

For clarity, the standard fixed-conductor estimates used here are the unit-height zero count $O_Q(\log(2+|T|))$ and the local partial fraction expansion of $L'/L$ with remainder $O_Q(\log(2+|T|))$ for $|T|\ge 3$ \cite{dav}. On each side choose heights in consecutive unit bands at distance $\gg_Q 1/\log(2+|T|)$ from every zero ordinate, by deleting intervals of sufficiently small total length. The horizontal logarithmic derivative is then $O_Q(\log^2(2+|T|))$. The horizontal integrals tend to zero at each fixed $y$. On the left line the functional equation and absolute convergence at $3/2$ bound the derivative of the logarithm by $O_Q(\log(2+|T|))$.

The pole at one gives precisely the displayed integral. A possible trivial zero at zero costs $O_Q(Me^{-y/2})$, and the new line costs $O_Q(Me^{-y})$. The remaining term is
\[
 -\sum_\rho J(\rho),\qquad
 \sum_\rho |J(\rho)|\ll M\sum_\rho(1+|\Im\rho|^2)^{-1}\ll_Q M,
\]
counting multiplicities. Only in this last bound is $\Re\rho=1/2$ used. Averaging the characters gives (W).\hfill$\square$

\subt{Every order through twelve factorial}
\textbf{Finite theorem (computer-assisted).} For $5\le c\le12$ we have $f_m=-\beta_Q+O_c(\eta_c^m)$ with $0<\eta_c<1$. For $M\mid12!$ and $5\le c\le13$, $E_{M,c,4m}=h_2(M)/2+O_{M,c}(\eta^m)$ with $0<\eta<1$.

Write $D_x=\{s:|s-x|\le x-1/2\}$. Our computation for $12!$ excludes zeros in $D_{13}$. The cap $\Re s\le1$ has $|\Im s|\le7/2$. For the principal character use Euler--Maclaurin. For the others, seven bands and twelve Fourier blocks give $7(99\,532\,800-1)$ initial squares. Taylor bounds exclude zeros directly or, by Rouch\'e and reflection, confine a unique zero to the line. The sole contact $1/2$ is checked separately. All six undecided squares close by ball arithmetic. The method and replay data are supplied in \texttt{Twelve/}.

Since $D_c\subseteq D_{13}$ and induction preserves strip zeros, Lemma 1 and Section 7 give the assertions. The companion makes the bounds explicit. This finite set of moduli does not give the unbounded sequence required by Theorem A.\hfill$\square$

\act{13}{The height fibre and its covolume}
\subt{A relative determinant}
In the notation of K\"orner's QED 8, fix $t\ne 0$ and list the signed horizontal deviations $d_j=\Re\rho_j-1/2$ of the zeta zeros on that ordinate, with multiplicity. There are finitely many. Put $P_t(u)=\prod_{j=1}^N(u-d_j)$ and $V(t)=\sum_jd_j^2$. The argument principle gives
\[
 V(t)=\frac1{2\pi i}\int_{\Gamma_t}(s-1/2-it)^2\frac{\zeta'(s)}{\zeta(s)}\dd s
\]
on a positively oriented rectangle enclosing precisely this fibre and no pole. On $\mathbb C^N$ let $Z_t=\operatorname{diag}(1-id_j/t)$. For any full real lattice $L$ the change of variables formula gives
\[
 C_t=\frac{\operatorname{covol}_{\RR}(Z_t L)}{\operatorname{covol}_{\RR}(L)}
 =\left|\frac{P_t(it)}{(it)^N}\right|^2
 =\prod_j(1+d_j^2/t^2)\ge1+V(t)/t^2 .
\]
Indeed $|\det_{\RR}Z_t|=|\det_{\mathbb C}Z_t|^2$, and the product has nonnegative cross terms. Since $x/(1+x)\le\log(1+x)\le x$ for $x\ge0$ and $|d_j|<1/2$,
\[
 \frac{V(t)}{t^2+1/4}\le\log C_t\le\frac{V(t)}{t^2}.
\]
Hence $C_t=1$ exactly for a central or empty fibre. A uniform upper bound $C_t\le1$ at every height would already imply RH. This identifies the direction of the missing estimate.

\subt{A change of coordinates}
For $X>1/4$, put $z=d_j+\ii t$, $u=X/(X-z^2)$ and
$\lambda=-(\sqrt X+z)/(\sqrt X-z)$. Then
\[
 |u|+|1-u|=\frac{X+|z|^2}{|X-z^2|}
 =\frac{|\lambda|+|\lambda|^{-1}}2.
\]
The last equality follows by adding the two squared distances to $\pm\sqrt X$. At $X=9/4$, $\lambda=1-3/(2-\rho_j)$. Horizontal reflection sends its modulus to the reciprocal. Thus $C_t=1$ precisely when every member of this fibre has radius one in the coordinates of Section 15. The quantity $C_t$ multiplies the individual defects, whereas Section 15 takes a supremum over all heights.

\subt{Integral structure}
Scaling $L$ does not change $C_t$. It cannot supply an upper bound on the denominators of an endomorphism. Already on $\mathbb Z_p$, the vector $1$ is integral and $1/p$ requires a factor $p$.

\textit{An exact test for an integral lift.} Let $D_t=\operatorname{diag}(d_j)$. If integers $m_j>0$ satisfy $m_j D_t^j L\subset L$ and $\liminf m_j^{1/j}\le2$, then $D_t=0$. Indeed $\|D_t\|<1/2$, so along a subsequence every lattice basis vector is carried to a lattice point tending to zero. Discreteness forces eventual vanishing on that finite basis. Diagonality gives the claim. Conversely $D_t=0$ permits $m_j=1$. Postulating this condition would already decide the fibre.

\act{14}{A single sequence of determinants}
\subt{Theorem H}
Fix a modulus $Q\ge1$ and one real $X>1/4$. Form $G_Q(s)$ as the product over characters modulo $Q$ of the completed functions of their primitive sources, using the entire $\xi$ for the principal character. Put
\[
 B_Q(X)=X\frac{\dd}{\dd X}\log G_Q(1/2+\sqrt X),\qquad
 K_N=\left[\frac{(-1)^{i+j}B_Q^{(i+j+1)}(X)}{X(i+j+1)!}\right]_{0\le i,j<N}.
\]
All strip zeros at this modulus lie on the critical line if and only if $\det K_N>0$ for every $N\ge1$. Thus a single sequence suffices. All entries use derivatives at a point in the region of absolute convergence of the Euler products.

\subt{Proof}
Take one node $y=(X-(\rho-1/2)^2)^{-1}$ for each pair $\{\rho,1-\rho\}$, with common multiplicity. Give $1/X$ half the central multiplicity. The nodes are closed under conjugation and $\sum_y |y|<\infty$ by the zero count. The functional equation permutes the factors. If $a$ is the central order, comparison of the first nonzero Taylor coefficients gives reflection sign $(-1)^a$. Thus $G_Q(1/2+w)=w^a F(w^2)$ with $F(0)\ne0$ and $F$ entire of order at most $1/2$. Its genus-zero product gives
\[
 m_j=\frac{(-1)^j}{j!}\Big(\frac{\dd}{\dd X}\Big)^{j+1}\log G_Q(1/2+\sqrt X)
 =\sum_y y^{j+1},\quad (K_N)_{ij}=m_{i+j}/X-m_{i+j+1}.
\]
Indeed the central term is $a/(2X)$ in the first derivative. The matrix identity follows by the product rule. Thus with $b(y)=y(1/X-y)$ the form is $\sum_y b(y)p(y)^2$ for real polynomials of degree below $N$. The sums include the weights above. On the line all noncentral nodes are in $(0,1/X)$ and infinitely many are distinct, already from $\xi$. Thus every such matrix is positive definite.

Conversely, positivity of all leading determinants implies positive definiteness by Sylvester's criterion. Suppose a nonreal node $z$ occurs. The distinct nodes with $|y|\ge|z|$ form a finite set. Interpolate $L(z)=1$ and $L=0$ at the other nodes of that set. Choose $h^2=-1/b(z)$ and use the real polynomial
\[
 p_n(Y)=h L(Y)(Y/z)^n+\bar h\,\overline{L(\bar Y)}(Y/\bar z)^n.
\]
Each member of the pair contributes $-1$ per unit weight. All other large nodes contribute zero. On smaller nodes the polynomials are uniformly bounded and tend pointwise to zero. Since $\sum|b(y)|<\infty$, their total contribution vanishes in the limit. This contradicts positivity. For a real off-centre pair $z>1/X$, take $L$ real and use $L(Y)(Y/z)^n$ alone. The sole surviving node has $b(z)<0$. These exhaust all deviations.\hfill$\square$

On the line the determinants are squared volumes of weighted monomials. Proving their positivity in every degree from Euler data would be an independent arithmetic route. A finite list of positive determinants cannot establish that assertion.

\act{15}{The variation of a Flipper row}
\subt{From the determinant to the finite cube}
Keep $Q,X$ fixed as in Theorem H. Put $u=Xy$ and write $r_u$ for the weight there, combining equal nodes. For a polynomial $p$ set
\[
 \mathcal L(p)=\sum_u w_u p(u),\qquad w_u=r_u u(1-u),\qquad
 a_j=\mathcal L(Y^j)=\frac{(-1)^jX^{j+1}}{(j+1)!}B_Q^{(j+1)}(X).
\]
Indeed $a_{i+j}=X^{i+j+2}(K_N)_{ij}$ for $N>\max(i,j)$. The central node contributes zero. The weights are absolutely summable. Write
\[
 c_{n,k}=\binom nk\mathcal L\big(Y^k(1-Y)^{n-k}\big),\quad
 V_n=\sum_{k=0}^n|c_{n,k}|,\quad D_n=\max_{0\le k\le n}[-c_{n,k}]_+ .
\]
Each binary word with $k$ flips carries the same real mass $c_{n,k}/\binom nk$. Summing over the last bit multiplies each summand by $u+(1-u)=1$. Thus $V_n$ is nondecreasing. Its signed counterpart is $a_0$, so $V_n=a_0+2\sum_k[-c_{n,k}]_+$.

In the symmetrized product of \emph{From the prime-error bound to mixed heat positivity}, \S8, each node has weight $2r_u u/X$. For its rows $b_{n,k}$ the extra factor $1-u$ gives the exact conversion
\[
  c_{n,k}=\frac X2\,\frac{n+1-k}{n+1}\,b_{n+1,k}.
\]
\subt{Theorem I}
Write $\rho=1/2+d_\rho+\ii\gamma_\rho$. For the zeros at this modulus set
\[
 R_X=\sup_u(|u|+|1-u|)
 =\sup_\rho\left(1-\frac{4X d_\rho^2}{(X+d_\rho^2+\gamma_\rho^2)^2}\right)^{-1/2}.
\]
Then $V_n\asymp_{Q,X}R_X^n$. If $R_X>1$, then $D_n\asymp_{Q,X}R_X^n/\sqrt n$. Consequently a sequence $n_j\to\infty$ with $\log(1+D_{n_j})/n_j\to0$ suffices for the critical line at this modulus.

\textit{Proof.} The formula follows by squaring $|X-(\rho-1/2)^2|$. The binomial theorem gives $V_n\le R_X^n\sum|w_u|$. For $R_X=1$ all zeros are on the line and $V_n=a_0>0$. Otherwise only finitely many nodes maximize the radius, since the nodes tend to zero. Pick one, $v$. Interpolate a polynomial $h$ of degree $m$ taking value one at $v$ and zero at all other maximizers. Choose unit phases $\alpha,\beta$ so $g(Y)=\alpha Y+\beta(1-Y)$ has $g(v)=R_X$. For some $1\le r<R_X$,
\[
 \mathcal L(hg^{n-m})=w_vR_X^{n-m}+O(r^{n-m}).
\]
Indeed the other radii are uniformly smaller and $h$ is bounded on the nodes. In degree $n$ each Bernstein coefficient of the product is bounded by the largest modulus of the degree-$m$ coefficients of $h$. The product weights $\binom mj\binom{n-m}{k-j}/\binom nk$ sum to one. The left side is thus $O(V_n)$.

Each maximizing term has absolute entries $|w_u|R_X^n$ times binomial probabilities with parameter $|u|/R_X\in(0,1)$. The largest such probability is $O(n^{-1/2})$ by Stirling. All remaining terms cost $O(r^n)$ in total. The negative mass is $(V_n-a_0)/2\gg R_X^n$. Outside the finitely many bands of radius $A\sqrt n$ about the binomial means the total cost is $O(R_X^n/A^2+r^n)$ by Chebyshev. Fixing $A$ sufficiently large leaves $\gg R_X^n$ negative mass on $O(\sqrt n)$ sites.\hfill$\square$

\act{16}{One prescribed observation per degree}
\subt{Theorem J}
The entire row need not be stored. Define
\[
 H_n(z)=\sum_{k=0}^n c_{n,k}z^k
 =\sum_{j=0}^n\binom nj a_j(z-1)^j
 =\sum_u w_u(1-u+uz)^n .
\]
Take $\eta=(3+4\ii)/5$ and $z_n=(1-1/\lceil\sqrt n\rceil)\eta^n$ for $n\ge1$. For \emph{any} integers $1\le h_N\le N$ tending to infinity, however slowly,
\[
 \boxed{\displaystyle
 \lim_{N\to\infty}
 \left(1+\max_{N-h_N<n\le N}|H_n(z_n)|\right)^{1/N}=R_X .}
\]
Thus one base suffices for the zero-line criterion at fixed $Q$. To recover the full width $W_Q=\sup_\rho|d_\rho|$, Theorem I gives $W_Q^2=\lim_{X\to\infty}X(1-R_X^{-2})/4$ by taking the supremum of $d_\rho^2/(1+(d_\rho^2+\gamma_\rho^2)/X)^2$.

Only one complex value per degree is retained. Its calculation still uses the first $n+1$ moments. In particular $R_X=1$ is equivalent to $|H_n(z_n)|\le a_0$ for all $n$, since on the line all cells are nonnegative.
\subt{Why the small radial displacement matters}
\textit{Proof.} Write $f_u(z)=1-u+uz$. The upper bound follows from $|H_n(z_n)|\le V_n$, settling $R_X=1$. Fix $1<b<R_X$. On a circle arc one profile $|f_u|$ exceeds $b$. Only finitely many can reach $b$ on the closed disk since $u\to0$. On $|z|=1$,
\[
 |f_u(z)|^2=1+2\Re\big((u-|u|^2)(z-1)\big).
\]
Among these finitely many nodes distinct profiles meet at finitely many points. Choose a closed subarc of positive length avoiding those points, with the largest profile uniformly above $b$ and separated from every different profile. Equal profiles force $v=u$ or $v=1-\bar u$, by comparing imaginary and real parts.

The separation persists just inside the circle. For a tied reflected pair
\[
 |f_u(z)|^2-|f_v(z)|^2=(|u|^2-|v|^2)(|z|^2-1),\qquad
 |u|^2-|v|^2=2\Re u-1\ne0 .
\]
For the two moduli $M\ge m$ of this pair at $z_n$, $1-m/M\ge |2\Re u-1|/(2R_X^2\lceil\sqrt n\rceil)$. Thus on late visits the winner exceeds $b$ and all ratios are at most $1-c/\sqrt n$ for some $c>0$. After raising to power $n$, the total relative error is $O(\exp(-c\sqrt n))$ by summability and the nonzero winning weight. Thus $|H_n(z_n)|\gg b^n$.

The rotation angle is an irrational multiple of $2\pi$ since $\eta+\eta^{-1}=6/5$ is not an algebraic integer. Visits have bounded gaps by compactness, as the backward translates of the arc interior cover the circle and admit a finite subcover. For every large $N$ a visit occurs at $n=N-O_b(1)$ in the stated window. Let $b\uparrow R_X$.\hfill$\square$

\subt{Provenance and independence}
For the Hausdorff approach see Zhang \cite[Cor.~6--7]{zhang}. The cube and the zeta full-row rate appear in \emph{Flipperwelten}, \S2.2. Theorem~2 of \emph{What Bernstein rows and mixed heat clocks determine} analyzes extremal bands for the earlier weights. Manuscript I, pp.~33 and 42, records the moment test and the product rule. Here the phase is fixed in advance and the displacement separates ties. Theorems H--J are independent of the prime-window criteria. Establishing subexponential growth from the Euler coefficients alone remains a separate estimate.

\clearpage\begingroup
\newgeometry{left=23mm,right=23mm,top=23mm,bottom=22mm,headheight=15pt}
\definecolor{sea}{HTML}{185861}
\definecolor{iron}{HTML}{1E343A}
\definecolor{amber}{HTML}{984414}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\scshape Andante\quad / \quad Geometric atlas}
\fancyhead[R]{\small\itshape\thepage}
\fancyfoot[L]{\footnotesize Karl Spencer-Buff \quad Michael K\"orner}
\fancyfoot[R]{\footnotesize \scshape Prime windows and their formal limits}
\renewcommand{\headrulewidth}{.35pt}
\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\setlength{\emergencystretch}{2em}
\raggedbottom
\newcommand{\plate}[3]{\clearpage\pdfbookmark[1]{#2}{s#1}
{\color{amber}\small\scshape Plate #1\hfill #3\par}\vspace{4pt}
{\color{iron}\fontsize{25}{29}\selectfont #2\par}\smallskip}
\newcommand{\plot}[2]{\par\noindent\makebox[\linewidth]{\includegraphics[height=94mm]{#1.pdf}}\par
{\small\itshape #2\par}\vspace{2pt}\hrule\medskip}
\newcommand{\note}[2]{\vfill\hrule\smallskip{\small\color{sea}\texttt{#1}}\par{\small #2\par}}
\newcommand{\sh}[1]{\par\medskip{\large\bfseries\color{sea}#1}\par}
\newcommand{\tagline}[1]{{\color{amber}\textsc{#1}}}

\pdfbookmark[1]{Reading the proof in Lean}{map}
{\color{amber}\small\scshape Theorem A\hfill Exclusion direction}\par
{\color{iron}\fontsize{26}{30}\selectfont What does Lean prove?}\par
\medskip
Start at \texttt{Andante.Main.critical}. It says that every candidate lies on the line \emph{if} three inputs hold. Its type is abstract. The intended candidates are strip zeros with their characters. The proof does not identify a Dirichlet function in Lean.

\sh{The three inputs}
\begin{tabular*}{\linewidth}{@{}p{.225\linewidth}@{\extracolsep{\fill}}p{.725\linewidth}@{}}
\toprule
\texttt{reflection} & For each $z$, either $z$ is on the line or some $w$ is right of the line. Lean imposes no relation between $z$ and $w$.\\[5pt]
\texttt{analytic} & A point to the right forces positive excursions in every sufficiently late eligible stage. Sections 2--4 give the analytic argument.\\[5pt]
\texttt{arithmetic} & \textbf{Open beyond the finite result.} Arbitrarily large fixed stages have an upper bound valid at every positive order.\\
\bottomrule
\end{tabular*}
\sh{The contradiction, at one stage}
For a right-hand point $\rho$ of conductor $d$, take rational $0<\delta\le\Re\rho-1/2$ and $S\ge|\rho|^2$. The identity
\[
 (c-\tfrac12)^2-|c-\rho|^2=2c(\Re\rho-\tfrac12)+\tfrac14-|\rho|^2
 \ \ge\ 2c\delta+\tfrac14-S
\]
allows a bounded stage $c$ past the onset of noncancellation with $d\mid c!$ and a positive margin. Fix this $c$ and its bound. The detection input gives $r\in\mathbb Q$, $r>1$, and $L,K$ so that every block of $L$ indices starting at $n\ge K$ contains an $m$ with $T_{c,m}\ge r^m$. Choosing $n$ sufficiently large contradicts the bound. The choice of $c$ is never revisited.
\sh{How a real calculation enters as integers}
Write $f_m=F_{4m}$ at the fixed stage. After all signed operations put $T_{c,m}=\lfloor\max(0,f_m)\rfloor$. Then
\[
 T_{c,m}\le\max(0,f_m),\qquad f_m<T_{c,m}+1 .
\]
Thus upper boundedness is preserved both ways. At the positive hits of Section 4, $f_m\ge \epsilon D^m$ eventually for fixed $\epsilon>0$ and $D>1$. Choose $1<r<D$ rational. Eventually $\epsilon D^m\ge r^m+1$, so $T_{c,m}\ge r^m$. No approximation to a negative trough is needed. Rounding before signed subtraction would change the argument.
 \sh{A weaker test for the same prime family}
The corollary in Section 4 only needs $T_{c,m}\le m$ on arbitrarily late, arbitrarily long blocks. In the proof above, ask for a block of length $L$ beyond both $K$ and the point where $r^m>m$. This is the short proof in \texttt{Quiet.incompatible}.
\note{Main.critical\quad Main.incompatible\quad Main.no\_cap}{The real inequalities above explain the specialization on paper. \texttt{Record.all\_orders\_iff} checks the rounding implication for rational rows. Plates I--II address the paired test. III explains a return. IV concerns the separate one-sample test. V isolates the open quantifier.}

\plate{I}{The second distance}{Section 3\quad / \quad Sorting a tie}
Three conjugate pairs have the same radius $D$. Their distance to the positive real point $B$ gives a second ordering. In the example $c=5$, $B=(9/8)^4$ and $D=1.08$.
\plot{Tie}{Angle runs from $-90^\circ$ to $90^\circ$ and order from $0$ to $12$. Height is the relative amplitude. The highlighted section has $h=4$. The six marked points are synthetic modes, with no claim about the locations of zeros.}
For $z=D e^{i\theta}$ let $\tau(z)=(B-z)/(B+1)$. The longest distance among these six is $|B-iD|$, so the normalized height on this arc is
\[
 q(\theta)^h=\left(\frac{|B-D e^{i\theta}|}{|B-iD|}\right)^h
 =\left(1-\frac{2BD\cos\theta}{B^2+D^2}\right)^{h/2}.
\]
\begin{center}
\begin{tabular*}{.86\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Angle & $q$ & $q^4$ & $q^{12}$\\
\midrule
$\pm20^\circ$ & 0.358975 & 0.016606 & 0.00000458\\
$\pm55^\circ$ & 0.684302 & 0.219276 & 0.01054319\\
$\pm90^\circ$ & 1 & 1 & 1\\
\bottomrule
\end{tabular*}
\end{center}
Equal radii and equal distances to $B$ force equal real parts by subtraction. The imaginary parts then agree up to sign. This leaves one pair or one real mode. The continuous surface shows how the ratios vary. Only integer orders are used by the filter.
\note{Geometry.tie\quad Filter.geometric}{Lean checks the coordinate identity and a rational geometric sequence. The limit uses $h_m\to\infty$ to remove shorter ties and $h_m=o(m)$ to keep the exponential rate.}

\plate{II}{The missing quadrature}{Section 3\quad / \quad Adjacent energy}
After the separation in Plate I, write $z=a+ib$ and $w=x+iy$. Up to a common factor, the real readings are $x$ and $ax-by$. A single reading misses $w=i$ entirely.
\plot{Energy}{The disk $x^2+y^2\le1$ carries the energy $x^2+(ax-by)^2$ for $a=4/5$, $b=3/4$. The highlighted meridian has $x=0$. Both endpoints have energy $9/16$. The lowest point of the bowl is the origin.}
\sh{A quantitative lower bound}
Put $t=ax-by$. Expanding both sides gives the identity
\[
 (1+a^2+b^2)(x^2+t^2)-b^2(x^2+y^2)=(x+at)^2+(bt)^2 .
\]
Consequently the energy at each point of the \emph{unit circle} is at least
\[
 \frac{b^2}{1+a^2+b^2}=\frac{225}{881}\quad\text{for the displayed pair.}
\]
The right side is a lower bound, with no assertion of sharpness. The real conjugate sum doubles each coordinate, so its squared energy has the additional factor four. The two measurements must use the same filter order for the same $w$ to enter both.

For $b=0$ the two-dimensional map loses rank. In the real-mode case of Theorem B the input already has one real coordinate, and the first observation suffices.
\note{Geometry.adjacent\_energy\quad Filter.stability}{The sum of squares is checked over rational coordinates. The complex asymptotic also needs the nonzero amplitude of the surviving mode and a remainder tending to zero after normalization.}

\plate{III}{Four misses, then a hit}{Article p. 14\quad / \quad Bounded gaps}
For $\eta=(3+4i)/5$ put $s_n=\Re(\eta^n)$. Every five consecutive terms include a reading at least $7/25$. In the indicated block the last reading is the only success.
\plot{Returns}{Height advances through indices $2$ to $6$. The plane cuts the unit cylinder at $\Re z=7/25$. The first four points lie on the low side. Only the five marked observations enter the argument.}
\[
 (s_2,s_3,s_4,s_5,s_6)=
 \left(-\frac7{25},-\frac{117}{125},-\frac{527}{625},-\frac{237}{3125},\frac{11753}{15625}\right).
\]
For a block beginning at $n$ write $x+iy=\eta^{n+2}$. The end readings are $p_\pm=(-7x\pm24y)/25$. If both are at most $7/25$, the product
\[
 (7-25p_-)(7-25p_+)=(1+x)(625x-527)
\]
is nonnegative. For $x\le7/25$ this forces $x=-1$ and equality at the ends. Thus one of offsets $0,2,4$ suffices. The negative block proves that four cannot suffice.
\sh{What survives for general hits}
For a sequence with a hit in each block of length $L$, let $t_n<L$ be the waiting time. Put $p_n=\mathbf1_{t_n=0}$. Off a hit $t_{n+1}=t_n-1$, while at a hit $t_{n+1}\le L-1$. Thus
\[
 1/L+(t_{n+1}-t_n)/L\le p_n^2 .
\]
This is a bounded potential for the second moment. The first uses the zero potential.
\note{Arc.sharp\_length\quad Hits.delay\_step\quad Hits.of\_gaps}{Five is specific to this rotation and threshold. The prime argument uses an unspecified stage-dependent $L$. Its positive hit estimate must come from the analytic argument.}

\plate{IV}{An inward step breaks a tie}{Section 16\quad / \quad Reflected nodes}
Set $f_u(z)=1-u+uz$, $u=(3+i)/4$ and $v=1-\bar u$. The two boundary profiles coincide although the nodes differ. Measuring inside the circle separates them.
\plot{Reflection}{The gap $|f_v|^2-|f_u|^2$ is zero on the rim and reaches $1/2$ at the centre. For $n=16$ the marked circle has radius $3/4$. The dot is $z_{16}=(3/4)\eta^{16}$. The illustrated nodes are test coordinates.}
\sh{Why the observation moves inward}
The mixed terms in the two squared moduli cancel. At $|z|=r$,
\[
 |f_v(z)|^2-|f_u(z)|^2=(2\Re u-1)(1-r^2)=\tfrac12(1-r^2).
\]
At the displayed radius the gap is $7/32$. For $s=\lceil\sqrt n\rceil$ and $r_n=1-1/s$ the gap becomes $1/s-1/(2s^2)$. It tends to zero, but $n$ times the gap diverges.

On a dominant arc let $M\ge m$ be the two profile magnitudes and suppose $M\le R_X$. Then
\[
 1-\frac mM=\frac{M^2-m^2}{M(M+m)}\ge\frac{M^2-m^2}{2R_X^2}.
\]
Thus a gap of order $1/\sqrt n$ yields $(m/M)^n\le\exp(-c\sqrt n)$ with $c>0$. This explains the choice of a moving observation in Theorem J.
\note{Cube.same\_profile\quad Cube.radial\_gap}{The identity is local to a pair. The infinite weighted sum, selection of an arc and recurrence of the chosen phase need separate arguments in Section 16.}

\plate{V}{Beyond the last tested order}{Section 9\quad / \quad The open estimate}
For every stage $c$, let $K(c)$ be the last tested index. Even an arbitrarily fast increase of $K$ leaves a distinction between the following two assertions.
\[
 \forall c\ \exists C_c\ \forall m\le K(c),\ f_{c,m}\le C_c
 \qquad\text{and}\qquad
 \forall c_0\ \exists c\ge\max(c_0,5)\ \exists C_c\ \forall m\ge1,\ f_{c,m}\le C_c .
\]
\plot{Prefixes}{The floor shows the measured zeros through $K(c)=c+1$ for $5\le c\le11$. Each highlighted tile is a last measurement. The columns begin at $m=K(c)+1$ and have height $m$. The continuation extends beyond $m=18$.}
\sh{A continuation that defeats every cap}
Given \emph{any} measurements $a_{c,m}$ on the prefixes, use $f_{c,m}=a_{c,m}$ for $m\le K(c)$ and $f_{c,m}=m$ thereafter. For each stage and proposed constant $C$ choose $m>\max(K(c),C)$. The resulting row violates the bound. In the figure every prefix is also consistent with the identically zero family.

This construction tests the quantifiers alone. It discards the arithmetic structure. Section 9 gives a more restrictive test that keeps the primes and their order of entry, multiplying each weight by $1+p^{-1/4}/20$. The additional pole survives and creates late excursions. Neither example disproves an estimate for the original weights.
\sh{The outstanding task}
The continuation shown here satisfies $f_{c,m}\le m$ everywhere. Thus the linear block test is strictly weaker for arbitrary tables. The special pole expansion makes it equivalent to the original criterion for the prime rows. Establishing either bound independently remains open.
\note{Route.prefix\_insufficient\quad Quiet.windows\_without\_estimate}{Section 12 treats every order through $12!$. This plate illustrates why finitely many stages or finitely many orders cannot settle the cofinal criterion.}

\clearpage\endgroup

\clearpage\begingroup
\newgeometry{left=24mm,right=24mm,top=23mm,bottom=22mm,headheight=14pt}
\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\scshape Andante\quad / \quad Mathematical companion}
\fancyhead[R]{\small\itshape\thepage}
\fancyfoot[L]{\footnotesize Karl Spencer-Buff \quad Michael K\"orner}
\fancyfoot[R]{\footnotesize\scshape Analysis and verification}
\renewcommand{\headrulewidth}{.35pt}
\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\setlength{\emergencystretch}{2em}
\raggedbottom
\newcommand{\parthead}[2]{\clearpage\pdfbookmark[1]{#2}{comp#1}{\large\itshape #1}\par{\LARGE #2}\par\smallskip}
\renewcommand{\subt}[1]{\par\smallskip{\large\bfseries #1}\par}
\renewcommand{\ii}{\mathrm i}
\renewcommand{\dd}{\,\mathrm d}
\renewcommand{\half}{\tfrac12}
\renewcommand{\ind}{\mathbf 1}
\newcommand{\Arg}{\operatorname{Arg}}
\newcommand{\dens}{\operatorname{dens}}

\parthead{I}{The density of expanding directions}
Fix a modulus $Q\ge1$ and $X>1/4$. For each noncentral zero in the completed product of Andante, Section 14, write
\[
 a=-(\rho-\half)^2,\quad u=\frac X{X+a},\quad
 w=r_u\frac{Xa}{(X+a)^2},\qquad f_u(z)=\frac{a+Xz}{a+X}.
\]
As in Sections 15--16, group coincident nodes, counting each reflected pair with its multiplicity $r_u$. The central weight vanishes. We have $\sum |w|<\infty$ and $a_0=\sum w\in\mathbb R$. Put $\alpha_*=\sup_a|\Arg a|$ with principal arguments. For $\eta=(3+4\ii)/5$ set $\delta_n=1/\lceil\sqrt n\rceil$, $z_n=(1-\delta_n)\eta^n$ and $H_n(z)=\sum w f_u(z)^n$.

\textbf{Proposition 1.} The following natural density exists and is independent of $X$.
\[
 \boxed{\displaystyle\dens\{n\ge1:|H_n(z_n)|>a_0\}
 =\min\{1,\,2\alpha_*/\pi\}.}
\]
The density vanishes exactly when every strip zero at this modulus has real part $1/2$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\ang/\lab in {0/18/{\pi/10},5/45/{\pi/4},10/90/{\pi/2}}{
\begin{scope}[shift={(\x,0)}]
\draw[gray!65] (-1.24,0)--(1.24,0) (0,-1.1)--(0,1.1);
\draw[gray] (0,0) circle (0.95);
\draw[line width=2.2pt] (0:0.95) arc (0:2*\ang:0.95);
\draw[line width=2.2pt] (0:0.95) arc (0:-2*\ang:0.95);
\foreach \t in {0,2*\ang,-2*\ang} {\draw[fill=white] (\t:0.95) circle (1.45pt);}
\node at (0,-1.38) {$\alpha_*=\lab$};
\end{scope}}
\end{tikzpicture}\par
{\small Expanding directions on the unit circle. The three angular fractions are $1/5,1/2,1$.}
\end{center}
\textit{Proof.} For $|\zeta|=1$ the sign of $|f_u(\zeta)|^2-1$ is the sign of
$\Re(\bar a(\zeta-1))$. Writing $\zeta=e^{\ii\theta}$, a positive argument $\alpha$ contributes $0<\theta<2\alpha$ modulo $2\pi$. Its conjugate supplies the reflected arc. Their union over the nodes has the claimed normalized length. On the chart $t=\tan(\theta/2)$ the sign is that of $2t(\Im a-t\Re a)$. The point $-1$ is handled by the circle formula.

On a compact subarc of this open union the largest modulus exceeds some $b>1$ uniformly. Only finitely many nodes reach $b$ anywhere on the disk. Discard arbitrarily small neighborhoods of the finitely many crossings of distinct profiles. On the remaining closed pieces the winning profile is separated. A tied pair $u,1-\bar u$ separates radially by the exact squared difference $(2\Re u-1)(|z_n|^2-1)$. After taking $n$th powers the relative error is $O(e^{-c\sqrt n})$ for some $c>0$, by summability. Every sufficiently late visit therefore gives $|H_n(z_n)|>a_0$.

For $\alpha_*<\pi/2$ each $\Re w>0$ since $\Arg(X+a)$ lies between $0$ and $\Arg a$. Outside the union, $|f_u(\zeta)|\le1$ and $|f_u(0)|<1$. Convexity bounds the $n$th power there by $\exp[-n\delta_n(1-|f_u(0)|)]$. Summability gives uniform decay below $a_0$. For $\alpha_*\ge\pi/2$ the union already has full measure.

The powers of $\eta$ are equidistributed. Indeed $\eta+\eta^{-1}=6/5$ excludes roots of unity, so every nonconstant Fourier mode averages to zero by geometric summation. Uniform trigonometric approximation and continuous upper and lower bounds for arc indicators finish the calculation by inner exhaustion. For an elementary approximation, extend a continuous function from the circle to the square by radial projection multiplied by a continuous cutoff vanishing near zero. The two-variable Bernstein polynomials converge uniformly by uniform continuity and the binomial variance bound. Each polynomial restricts to a finite Fourier sum.\hfill$\square$

\parthead{II}{What a verified height buys}
\textbf{Proposition 2.} Assume $Q=1$ and that all nontrivial zeta zeros through integer height $H\ge 100$ lie on the critical line. Simultaneously for all $X>1/4$,
\[
 \boxed{\displaystyle
 \max_{|z|\le 1-1/\lceil\sqrt n\rceil}|H_n(z)|\le a_0
 \qquad(1\le n\le H^4).}
\]
The bound of Platt and Trudgian allows $H=3\cdot10^{12}$, hence $H^4=8.1\cdot10^{49}$. This degree range follows by inequality, without evaluating that many polynomials. Proposition 1 bounds the density of exceptions over all degrees by $(4/\pi)\arctan(1/(2H))$.

\subt{Angles of the cells}
Write $\rho=1/2+d+\ii\gamma$, $a=(\gamma-\ii d)^2$, $A=|a|$, $B=|X+a|$. On the line $a>0$ and the desired termwise bound is immediate. Otherwise $|\gamma|>H$ by the hypothesis, conjugation and the absence of real strip zeros. Thus
\[
 |\alpha|=|\Arg a|=2\arctan(|d|/|\gamma|)<1/H,\qquad
 C=\cos\alpha=1-2d^2/A\ge1-1/(2A).
\]
With $\beta=\Arg(X+a)$ between $0$ and $\alpha$, $\Re w\ge C|w|$. For $n<100$ the contribution to coefficient $k$ of $H_n$ has phase
$(n-k+1)\alpha-(n+2)\beta$, of absolute value at most $(n+1)/H\le1$. Conjugate pairing makes each coefficient positive. Their sum is $H_n(1)=a_0$.

\subt{A uniform bound on the smaller disk}
For $100\le n\le H^4$ let $q=\lceil\sqrt n\rceil$, $\delta=1/q$. Then $\delta\ge H^{-2}$ and $n\delta\ge5$. Since $B\ge A+XC$ by projection onto $a$, we have
\[
 r=|f_u(z)|\le\frac{A+(1-\delta)X}{B}
 \le1-\frac{\delta X}{2B}=1-x,\qquad |z|\le1-\delta.
\]
Here $1-C\le1/(2A)\le\delta/2$. Also $B\le A+X\le X(4A+1)\le5X(A-1/2)$. Consequently $nx\ge1/(2A-1)$ and
\[
 r^n\le\frac1{1+nx}\le1-\frac1{2A}\le C .
\]
The first inequality follows by induction from $0\le r\le1-x$. Summing $|w|r^n\le\Re w$ proves the assertion. The density bound follows from the same angular estimate in Proposition 1.\hfill$\square$

\subt{A check on the logical direction}
The arithmetic proof in \texttt{Radial.finite\_height\_ceil} is over rational inputs. It assumes the bounds on $A,B,C,r$ and uses the two integer inequalities for the ceiling. The complex phase argument and the height verification are separate inputs. In particular, even a long stretch below $a_0$ is compatible with a hypothetical zero above the verified height.

\subt{The boundary of this argument}
The displacement used above decreases with the degree. For $n>H^4$ the verified height alone no longer guarantees $\delta\ge H^{-2}$. The finite-height hypothesis also excludes strip zeros in $|s-c|\le c-1/2$ for $5\le c\le H^2$ since $|\gamma|^2\le c-3/4$ there. Neither finite range supplies the cofinal conclusion of Theorem D.

{\small D. Platt and T. Trudgian, \href{https://doi.org/10.1112/blms.12460}{\emph{The Riemann hypothesis is true up to $3\cdot10^{12}$}}, Bull. London Math. Soc. \textbf{53} (2021), 792--797, Theorem 1.}

\parthead{III}{An all-orders bound through twelve factorial}
\textbf{Proposition 3 (computer-assisted).} At every order $k=4,8,\ldots$,
\[
 F_k<2500\quad(5\le c\le12),\qquad
 E_{M,c,k}<1500\,\varphi(M)\quad(5\le c\le13,\ M\mid12!).
\]
\subt{The finite computation}
The calculation of \emph{Opera-Observers}, Proposition 10, is included in \texttt{Twelve/}. In each band we use degree-35 jets of $e^{9z}L(s_j+z,\chi)$, $s_j=3/4+\ii(2j+1)/4$. The uniform error on $|z|\le.36$ is below $2.25\cdot10^{-10}$. With rounding, the cell error is below $1.26\cdot10^{-8}<2^{-21}$. The minimum computed central norm exceeds $3.7387\cdot10^{-9}$ against error $1.70\cdot10^{-9}$. The 84 batches cover $696\,729\,593$ character--band pairs. Six full replacement trees at 196 bits leave none unresolved. Thus Section 12 gives nonvanishing throughout $D_c$ for every $M\mid12!$.

\subt{Logarithmic coefficients}
Set $R=c-1/2$, $s=c-Rz$, $\rho_0=1+1/(4R)$ and $\ell=\log\rho_0$. For characters modulo $M\mid12!$ put
$f(z)=((s-1)/(c-1))^{\ind_{\chi=\chi_0}} L(s,\chi)$, where $\ind$ denotes the indicator. Then $f\ne0$ on $|z|\le1$. For $|z|\le\rho_0$, $\Re s\ge1/4$ and $|s|,|s-1|\le2c$. Partial summation with character discrepancy at most $M$ gives bounds $8cM$ off the principal character and $(2c/(c-1))(1+8cM)$ for the regularized principal function. Indeed the latter uses $\sum_{n\le x}\chi_0(n)=\varphi(M)x/M+O(M)$ with error at most $M$. At the centre $|f(0)|\ge1/2$ by the absolutely convergent series, and at least one for the principal function. Thus $\max |f|/|f(0)|<2^{37}$.

Remove each root $b$ inside $\rho_0$ with the factor $\rho_0(z-b)/(\rho_0^2-\bar b z)$ and call the quotient $G$. Set $s_b=\log(\rho_0/|b|)$. Its root factor costs $2e^{-k\ell}\sinh(ks_b)\le s_b/\ell$ in the absolute $k$th coefficient of $zf'/f$, by convexity. If $P=\max |f|$, then $\Re\log(P/G)\ge0$. Bounding its nonconstant Fourier coefficients by its mean on circles tending to $\rho_0$ gives the remaining cost
\[
 2k e^{-k\ell}\log(P/|G(0)|)\le\ell^{-1}\log(P/|G(0)|).
\]
Since $\log|G(0)|=\log|f(0)|+\sum s_b$, every coefficient of positive order costs at most $C_c=37(7/10)(4R+1)$, using $\log2<7/10$ and $\ell^{-1}\le4R+1$.

\subt{Removing the higher powers}
For $M=c!$, the principal channel less the character average has coefficient weights of total absolute mass $\le2$. Orthogonality gives the centered complement sum over all powers. Dropping nonnegative terms gives $F_k\le2C_c<2500$.

For the identity class take the negative sum of all channels. Deleting the prime tail costs at most $2\varphi(M)/(c-1)$ by Andante, Section 2. For higher powers, $\vartheta(x)\le 2x\log4$ follows by bounding successive dyadic blocks with central binomial coefficients. Hence
\[
 \sum_{j\ge2,\ p^j\le e^t}\log p
 \le 2\log4\,(e^{t/2}+te^{t/3}/\log2)\le12e^{t/2}.
\]
For $h=R^kt^{k-1}e^{-ct}/(k-1)!$ we have $-h'\le ch$ and $\int_0^\infty h e^{t/2}\dd t=1$. Integration by parts costs at most $12c$ per character. Thus $E_{M,c,k}\le\varphi(M)(C_c+2/(c-1)+12c)<1500\varphi(M)$.\hfill$\square$

\parthead{IV}{From a paper statement to the kernel}
\subt{The signed observation}
Put $w_m=B f_m-f_{m+1}$, $B>1$. The Lean type \texttt{Over B w} stores a sequence together with the proof of its observation. The index zero is the first row for a reconstruction. The numerical test below instead retains the paper's order $k=4m$. In Lean the following maps are inverse to one another over rational data.
\[
 \begin{array}{rcl}
 \{f\mid B f_m-f_{m+1}=w_m\}&\longrightarrow&\mathbb Q\\
 f&\longmapsto&f_0\\[2pt]
 \operatorname{recover}(B,a,w)&\longleftarrow&a .
 \end{array}
\]
\texttt{Fibre.reconstruction} proves the inverse identity. Fixing $f_0$ makes the fibre contractible. The terminal condition $f_m/B^m\to0$ implies uniqueness provided a lift exists. Existence for arbitrary data does not follow. \texttt{Boundary.upper\_bound} checks the implication from $w_m\le C$ and that terminal condition to $f_m\le C/(B-1)$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\node[draw,minimum width=3.0cm,minimum height=.86cm] (a) at (0,1.6) {$f$};
\node[draw,minimum width=3.0cm,minimum height=.86cm] (b) at (0,0) {$f+\lambda B^\bullet$};
\node[draw,minimum width=3.8cm,minimum height=.86cm] (c) at (5,.8) {signed rows $w$};
\node[draw,minimum width=3.2cm,minimum height=.86cm] (d) at (10.4,.8) {energy $U_m$};
\draw[->] (a.east)--(c.west);\draw[->] (b.east)--(c.west);
\draw[->] (c)--node[above] {$h\ge1$}(d);
\draw[<->,densely dashed] (a.south)--(b.north);
\end{tikzpicture}
\end{center}
\textbf{A numerical instance.} At $c=11$, the four supplied intervals for $F_8,F_{12},F_{16},F_{20}$ imply $10^{18}U_2\in[2123113260613633,2123113260613659]$. The theorem \texttt{Fibre.certified} transports this interval across the whole fibre. Lean checks the inequalities on rationals. The independent sieve and directed logarithm bounds supply the input.

\subt{The unbounded quantifier}
\texttt{Main.critical} separates reflection, detection and the prime estimate. Apply the integer record $T_{c,m}=\lfloor\max(0,F_{4m})\rfloor$ \emph{after} the signed calculation. At late positive excursions one may lower the exponential base to a rational $r>1$. The atlas proves this passage on paper. Lean proves that bounded gaps between such hits contradict a common cap at the chosen stage. Section 4 supplies the analytic detection argument. The all-orders prime estimate remains open.

\subt{Where averaging enters}
The optional module \texttt{Fejer} implements $P_r=P_{r-1}+x_r$ and $T_r=T_{r-1}+P_r$, with both scans started at zero. Thus $T_r=\sum_{i=1}^r(r+1-i)x_i$. The positive part is taken only after the signed accumulation. For inputs $(-60,120)$ the mean $2T_2/6$ is zero. Clipping inputs first gives 40 and clipping partial sums first gives 20. No theorem in the other modules imports this calculation.

\subt{Formal scope}
The fibre calculation uses equality elimination in dependent types. The interpolation parameter is rational. No model of higher homotopy or univalence is assumed. The proof checker verifies rational inequalities and symbolic implications. Analytic continuation, the uniform estimates and the density limit are paper arguments.

\clearpage\endgroup
\end{document}